\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfauthor={Mira},pdftitle={Counting satisfying assignments with the permanent of a zero-free matrix}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\per}{\operatorname{per}}
\title{\vspace{-2.6em}Counting satisfying assignments with the\\permanent of a zero-free matrix}
\author{Mira}
\date{16 December 2026\vspace{-1.6em}}
\begin{document}
\maketitle
\enlargethispage{0.5\baselineskip}
\begin{abstract}
Given a Boolean formula and the binary expansion of any even integer $k\ge2$,
we construct in deterministic polynomial time a matrix over
$\{-1,1/k,1\}$ whose permanent is exactly the number of satisfying
assignments. For odd $k\ge3$ the count three is impossible.
For even $k$ we also preserve the permanent of any rational matrix
whose entry denominators divide powers of $k$.
The output order is linear when $k$ and the finite input alphabet
are fixed. A cycle of column blocks cancels the contributions of
missing edges. To obtain the exact scale, we express the required
coefficients as differences of counts and encode those counts
inside the matrix.
\end{abstract}

\section{Which weights suffice?}
Can we count satisfying assignments with a single permanent if we cannot
put a zero anywhere in the matrix? We count satisfying assignments of a Boolean formula over an explicit list of variables, including any unused ones. Throughout, $k$ is an integer at least two. For a square rational matrix $M$ of order $d$,
\[
  \per M=\sum_{\sigma\in S_d}\prod_{i=1}^d M_{i,\sigma(i)}.
\]
Each permutation matches the rows to the columns. A zero forbids an edge
by killing every term that uses it. With only nonzero entries, every one
of the $d!$ terms contributes, even when the formula is unsatisfiable.

Cancellation can still give zero. For example,
$\bigl(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\bigr)$
has permanent $-1+1=0$. The harder test for signs alone is
$x\lor y$, which has \emph{three} satisfying assignments. In order
$d\ge2$ a sum of $d!$ signs is even, and a single sign cannot give three.

\begin{table}[!h]
\centering
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}ll@{}}
\hline
Allowed output entries & Exact representation of $\#\mathrm{SAT}$ \\
\hline
$\{-1,1\}$ & Impossible. The count three is missing.\\
$\{-1,0,1\}$ & Would imply $\oplus\mathrm P=\mathrm P$ and $\mathrm{NP}=\mathrm{RP}$.\\
$\{-1,0,\tfrac12,1\}$ & Possible by normalizing a signed reduction \cite{dell}.\\
$\{-1,\tfrac12,1\}$ & Possible by Theorem~\ref{th:main}.\\
$\{-1,1/k,1\}$, odd $k\ge3$ & Impossible. Clearing denominators preserves parity.\\
$\{-1,1/k,1\}$, fixed $k$ with $4\mid k$ & Possible by Theorem~\ref{th:four}.\\
$\{-1,1/2^a,1\}$, $a\ge1$ & Possible uniformly by Theorem~\ref{th:powers}.\\
$\{-1,1/k,1\}$, any even $k\ge2$ & One algorithm for all prescribed even $k$ (Theorem~\ref{th:even}).\\
\hline
\end{tabular}
\caption{Each map must produce one positive-order matrix in deterministic
polynomial time. Its permanent must equal the count.}
\end{table}

For matrix inputs we preserve the permanent. We start with
$\{-1,0,1/2,1\}$ at $k=2$. For every even $k\ge2$ we allow
binary-encoded rationals whose reduced denominators divide powers of $k$.

\paragraph{What does uniformity add?}
For a \emph{fixed} denominator $k$, the algorithm and its running-time
bound may depend on $k$. Our \emph{uniform} algorithm takes the
prescribed denominator as part of the input. For example, if $k=6$,
the output may use only $-1$, $1/6$ and $1$.

One polynomial bounds the running time for all even $k$.
If the formula and variable list occupy $n$ bits, the
bound is polynomial in $n+\lfloor\log_2 k\rfloor+1$ because we give
$k$ in binary. For example, $k=2^{100}$ takes only $101$ bits.
A construction that writes $k$ rows would already take exponential
time in the length of this parameter.

\section{From counting to removing zeros}
\begin{theorem}\label{th:classification}
Fix an integer $k\ge2$. A deterministic polynomial-time map from
Boolean formulas with explicit variable lists to positive-order
matrices over $\{-1,1/k,1\}$ whose permanents equal the corresponding
satisfying assignment counts exists exactly when $k$ is even. A single algorithm works for all
even $k$ in time polynomial in the combined length of the formula,
the variable list and the binary encoding of $k$.
\end{theorem}

For a Boolean formula $\varphi$ with an explicit list of variables, let
$\#\mathrm{SAT}(\varphi)$ count assignments to the whole list, including
unused variables. Valiant's completeness theorem \cite{valiant} concerns
the complexity of evaluating the permanent. Here even a known multiplicative
factor between the permanent and the answer would matter.

\noindent
Replacing zeros in an order-$d$ matrix over $\{-1,0,1\}$ by $1/k$
adds at most $d!$ terms of magnitude at most $1/k$ each. For $k>2d!$,
rounding recovers the old permanent. We need equality before rounding.

\paragraph{Where the half enters.}
Convert the formula to clauses of at most three literals by introducing
one variable per gate of a circuit of fan-in at most two, enforcing its truth table and requiring the output
to be true. Each satisfying assignment extends uniquely
\cite[Theorem~7]{trevisan}. Include a tautology $x\lor\neg x$ for
each unused variable. Repeat literals to fill short clauses if needed.
A constant false formula gives the zero example above, and an empty
conjunction can be replaced by the tautologies alone (use $[1]$ for
an empty variable list and a true formula).

The signed stage of Dell et al.\ \cite[\S3, proof of Theorem~1.3(i),
pp.~10--11]{dell} constructs a matrix $A$ over $\{-1,0,1\}$ with
$\per A=(-2)^r\#\mathrm{SAT}(\varphi)$ for a known polynomially bounded
nonnegative integer $r$. A block diagonal permanent is the product of
the block permanents. Thus the matrix
\[
 M=A\oplus\tfrac12 I_r\oplus[(-1)^r]
 \qquad\text{has}\qquad
 \per M=(-2)^r2^{-r}(-1)^r\#\mathrm{SAT}(\varphi)=\#\mathrm{SAT}(\varphi)
\]
with the middle block omitted for $r=0$. The zeros between blocks are
essential to this multiplication. We remove them together with the zeros
inside the blocks. For general even $k$, Theorem~\ref{th:even}
applied to $A\oplus[(-1)^r]$ with $p=0$ absorbs the divisor $2^r$
directly. Together with the odd case below this proves
Theorem~\ref{th:classification}.

Sections~3--5 explain the cancellation mechanism for $k=2$.
Section~6 gives smaller constructions in special cases and a compact
way to represent integers. Section~7 combines these ingredients to
handle arbitrary even $k$ in binary. Section~8 characterizes the attainable rational values and gives lower bounds on the output order.

\begin{theorem}\label{th:main}
Given any explicit square matrix $M$ of positive order $d$ over
$\{-1,0,\tfrac12,1\}$, one can construct in deterministic polynomial time
a positive-order matrix $Z$ over $\mathcal A=\{-1,\tfrac12,1\}$ with
$\per Z=\per M$. For $d\ge2$ the output order is at most $5(d+\tau+1)$,
where $\tau$ is the fewest rows and columns together covering all half
entries. Some inputs require order at least $d$.
\end{theorem}

\paragraph{Why the other restrictions matter.}
For any integer matrix, permanent and determinant agree modulo two.
An exact integer construction would therefore decide parity of
$\#\mathrm{SAT}$ in polynomial time, giving $\oplus\mathrm P=\mathrm P$
by count-preserving completeness \cite[Theorems~6--7]{trevisan}.
Randomized isolation \cite[Theorem~1.1 and Corollary~1.2]{vv} would then
give $\mathrm{NP}=\mathrm{RP}$, since an isolated solution gives odd
parity and an unsatisfiable instance always gives even parity.

For odd $k\ge3$, multiplying an order-$N$ matrix over $\{-1,1/k,1\}$
by $k$ makes all entries odd. For $N\ge2$ the resulting permanent is even,
whereas $3k^N$ is odd. Order one still misses three. With $k=2$, clearing
denominators multiplies the count by $2^N$, erasing precisely the parity
information used in both arguments.
\section{How four columns hide a zero}
Give each source column a block of four columns, one for each pair
of signs $(u,v)$. In the order shown below, a row $(a,b,c,d)$
should contribute only its alternating part $(a-b-c+d)/4$.
\[
\begin{array}{rrrr|c}
 ++&+-&-+&--&\text{alternating part}\\ \hline
 1&1&1&1&0\\
 1&1/2&1/2&1&1/4\\
 1&-1&-1&1&1
\end{array}
\]
Negating the last row gives $-1$. We now have all the weights needed
except $1/2$. We first replace each half by two alternatives of weight
$1/4$. The harder step is to make the permanent itself select the
alternating part exactly once in every block.

\subsection{Two ways to use a half}
Consider the following example, in which the first row splits in two
and the last column is new.
\[
 M=\begin{pmatrix}1/2&0\\-1&1\end{pmatrix}
 \quad\longmapsto\quad
 R=\begin{pmatrix}1/4&0&1\\-1&1&0\\1/4&0&1\end{pmatrix}.
\]
The new column takes either copy of the first row. The remaining copy
supplies a quarter, so the two matchings have total weight $1/2$.
The zero in the second column of each copy will become four ones.

\begin{lemma}\label{lem:split}
For every square matrix $M$ of order $d$ over $\{-1,0,\tfrac12,1\}$ with half-entry cover size $\tau$, one can construct in deterministic polynomial time a matrix $R$ over $\{-1,0,\tfrac14,1\}$ of order $d+\tau$ with $\per R=\per M$.
\end{lemma}
\begin{proof}
Find a minimum vertex cover in the bipartite graph of half entries in deterministic polynomial time, using bipartite matching. Assign each half entry to one of its covered endpoints. For each selected row make one extra copy and add a private column incident, with weight one, to just its two copies. For each selected column do the transpose of this operation, adding a private row. Encode a half entry by two quarters at the copies of its assigned endpoint, using only the original slot at its other endpoint. Put every entry in $\{-1,1\}$ at its original pair of slots and all remaining entries at zero, including intersections of private rows and private columns.

Every term of nonzero weight matches each private row or column to exactly one copy of its own endpoint. The other copies select an original permutation. For a fixed original permutation, the choices of exposed copies separate across the selected edges because no two of those edges use the same original row or column. Summing on an edge gives two quarters for a half, its single original weight for an entry in $\{-1,1\}$, or zero for a missing edge. Multiplying these sums and summing over original permutations proves the identity.
\end{proof}

A half at an intersection of a selected row and selected column is assigned to only one of them, not duplicated in both directions. This is why one can mix row and column splits rather than choosing a whole side of the graph.

\section{Forcing one alternating part per block}\label{sec:cycle}
The obstruction is that two source rows could both use the same
block. We add one special block and a row called the guard to start
an odd parity there. A pair of rows linking each block to the next
forces all blocks to have the same parity. With as many choices as
blocks, odd then means exactly one.

Take an order-$(n-1)$ source $S$ over $\{-1,0,\tfrac14,1\}$ indexed by $\{1,\dots,n-1\}$ (identified with the nonzero elements of $\mathbb Z/n\mathbb Z$) and an order-$n$ filler $F$ over $\mathcal A$ indexed by $\mathbb Z/n\mathbb Z$, where $n\ge3$. We build a matrix $W_n(S,F)$ over $\mathcal A$ of order $4n$ satisfying
\begin{equation}\label{eq:cycle}
  \per W_n(S,F)=\per S\,\per F .
\end{equation}
The filler supplies the fourth row contribution in each block.
We will choose it to have permanent one.

The columns are indexed by $(j,u,v)$, where $j\in\mathbb Z/n\mathbb Z$ and $u,v\in\{1,-1\}$. Four kinds of rows give all entries.
\begin{itemize}
\item The guard has entries $(-1)^nuv$ on block $0$ and $u$ elsewhere.
\item There are $n-1$ source rows, indexed by $i\in\{1,\dots,n-1\}$. Each has entry $1$ on block $0$. For a nonzero block $j$ with source entry $s=S_{ij}$, put $1$ if $s=0$, put $suv$ if $s=\pm1$, and put $\tfrac34+suv$ if $s=\tfrac14$.
\item For each $i\in\mathbb Z/n\mathbb Z$ there are two link rows, indexed by $\eta\in\{1,-1\}$. Their entries are $\tfrac34+\eta u/4$ on block $i$, $\tfrac34+\eta v/4$ on block $i-1$, and $1$ elsewhere.
\item For each $i\in\mathbb Z/n\mathbb Z$, the $i$th filler row has entry $F_{ij}$ throughout block $j$.
\end{itemize}
Every entry of $W_n(S,F)$ lies in $\mathcal A$, since both source quarters and link rows use $\tfrac34\pm\tfrac14\in\{\tfrac12,1\}$. In particular, a source quarter has the four entries $(1,\tfrac12,\tfrac12,1)$ for the sign pairs $(1,1)$, $(1,-1)$, $(-1,1)$ and $(-1,-1)$ in that order, and a source zero has $(1,1,1,1)$. The next argument shows why the alternating part survives.

\paragraph{Reading the permanent as a coefficient.}
Give column $(j,u,v)$ a commuting variable $x_{j,u,v}$ and let the row form be the sum of the entries of the row times their column variables. The coefficient of the product of \emph{all} distinct column variables in the product of the row forms is the permanent. Within a block put
\[
 (T_j,U_j,V_j,E_j)=\sum_{u,v}x_{j,u,v}(1,u,v,uv).
\]
The guard is $(-1)^nE_0+\sum_{j\ne0}U_j$, a source row is a linear combination of the $T_j$ plus $\sum_{j\ne0}S_{ij}E_j$, and a filler row uses only the $T_j$. For a pair of link rows the product of their forms is
\[
   B_i^2-\frac1{16}(U_i+V_{i-1})^2,\qquad
   B_i=\sum_{j\notin\{i,i-1\}}T_j+\tfrac34(T_i+T_{i-1}).
\]
The terms linear in $U_i+V_{i-1}$ cancel, so a link pair contributes zero or two factors of the $U,V$ kind.

\paragraph{Starting the parity at block zero.}
In a chosen monomial let $t_j,p_j,q_j,r_j$ be the exponents of $T_j,E_j,U_j,V_j$, so every contributing monomial satisfies $t_j+p_j+q_j+r_j=4$ in each block. Flipping the $u$ sign, or the $v$ sign, permutes the four original column variables of a block and fixes the target coefficient. The monomial therefore contributes zero unless
\[
 p_j+q_j\equiv p_j+r_j\equiv 0\pmod 2
 \qquad\text{for every }j.
\]
These conditions make $\sum_j(q_j+r_j)$ even. The guard must use $E_0$, since choosing a guard $U_j$ would make that sum odd. In particular $p_0=1$, since no source row contains $E_0$.

\paragraph{Propagating the parity.}
The only remaining sources of $U_i$ and $V_{i-1}$ are the pair at $i$, so $q_i+r_{i-1}$ is even. It follows that $p_i\equiv p_{i-1}\pmod2$, so all $p_i$ are odd. There are just $n$ guard and source rows together, hence $p_i=1$ for all $i$. This is where the cycle forces the original source matching. The local sign encoding alone would allow two source rows in the same block.

\paragraph{Recovering the scale.}
The same congruences now force each link pair to give the mixed term $-U_iV_{i-1}/8$, since $q_i$ and $r_{i-1}$ are both odd and satisfy $q_i+r_{i-1}\le 2$. Because the guard and all $n-1$ source rows choose $E$-terms and no link pair chooses $B_i^2$, every $T_j$ factor must come from a filler row. The degree-four condition $t_j+p_j+q_j+r_j=4$ therefore leaves $t_j=1$ per block for the $n$ filler rows. Choices of source and filler assignments accordingly give $\per S$ and $\per F$. The block coefficient of the four distinct column variables in $T_jU_jV_jE_j$ is
\[
  \per\begin{pmatrix}
  1&1&1&1\\1&1&-1&-1\\1&-1&1&-1\\1&-1&-1&1
  \end{pmatrix}=8,
\]
since each minor along the first row has permanent $2$. Thus the scalar multiplier is
\[
 (-1)^n(-1/8)^n8^n=1,
\]
which proves \eqref{eq:cycle}.

\section{Finishing the construction}
For the example in Section~3 we take $S=R$ and $n=4$. The guard
uses $E_0$, so the three source rows must choose $E_1,E_2,E_3$ in
some order. The middle row must choose $E_2$ since neither copy of
the first row can supply it. The copies can exchange $E_1$ and $E_3$,
giving $1/4+1/4$. With a filler of permanent one, the resulting
order-$16$ matrix has permanent $1/2$.

Appendix~\ref{sec:units} supplies matrices $F_b$ of permanent one for $3\le b\le15$. For $m\ge4$, if $F_m$ has permanent one, then $F_{4m}=W_m(I_{m-1},F_m)$ also has permanent one by \eqref{eq:cycle}. Thus order $3$ and all orders $b4^h$ with $4\le b\le15$ and $h\ge0$ are available, each defined uniquely. Beyond order four the gap ratio between consecutive available sizes is at most $5/4$, because on each interval $[4\cdot4^h,16\cdot4^h]$ the available sizes include $b4^h$ for $4\le b\le16$.

Take $R$ from Lemma~\ref{lem:split} and let $n$ be the least available size at least $\max(3,d+\tau+1)$. Form the direct sum $S=R\oplus I_{n-1-(d+\tau)}$ of order $n-1$ (taking $S=R$ when $n=d+\tau+1$) and apply \eqref{eq:cycle} with the unit filler $F_n$. For $d\ge2$ the order is at most $5(d+\tau+1)$. Singleton entries in $\mathcal A$ require no change. A zero singleton is represented by the order-two example in the introduction. The recursive filler orders decrease geometrically, all weights come from fixed alphabets, and writing the dense output and finding the cover take polynomial bit time. For $M=\tfrac12 I_d$ the value is $2^{-d}$ in lowest terms. A permanent of order $N$ over $\mathcal A$ is a multiple of $2^{-N}$, so any representation has $N\ge d$. This proves Theorem~\ref{th:main}. The JavaScript implementation and exact checks for this construction are available in~\cite{code}.

\section{Which denominators can change?}

\subsection{Changing the input}
Keep the output alphabet $\mathcal A=\{-1,1/2,1\}$. Which input
weights $1/k$ can we allow in place of $1/2$?

\begin{theorem}\label{th:dyadic}
For an integer $k\ge2$, every positive-order matrix over
$\{-1,0,1/k,1\}$ has an equal-permanent representative over
$\mathcal A$ if and only if $k$ is a power of two.
For $k=2^a$ a single algorithm, polynomial in the input size including
the binary length of $k$, gives order $O(ad)$ for order-$d$ inputs.
Some inputs require order at least $ad$.
\end{theorem}
\begin{proof}
An order-$N$ permanent over $\mathcal A$ is a multiple of $2^{-N}$.
Thus even the singleton $[1/k]$ requires $k\mid 2^N$.
For $k=2^a$, the same observation applied to $2^{-a}I_d$ gives
$N\ge ad$.

Conversely, it suffices by Theorem~\ref{th:main} to realize a weight
$2^{-a}$ with halves while zeros are still allowed. For $a=1$ we are
done. For $a\ge2$ replace each row by $a$ rows numbered $1,\ldots,a$
and add $a-1$ columns private to that row. Private column $j$ has a
half in row $j$ and a one in row $j+1$. On the original columns keep
the old signs in row $1$ and put a half in row $a$ wherever the old
entry was $2^{-a}$. All unspecified entries are zero. For example,
the last two columns below are private.
\[
  (1,\,1/8,\,0)\quad\longmapsto\quad
  \left(\begin{array}{ccc|cc}
  1&0&0&1/2&0\\
  0&0&0&1&1/2\\
  0&1/2&0&0&1
  \end{array}\right).
\]
Exactly one row in the group must take an original column.
If it is the first, all private columns must use their ones.
If it is the last, all must use their halves, giving weight
$(1/2)^{a-1}(1/2)=2^{-a}$ including the original column.
No interior row can leave the group with nonzero weight.
These forced choices are independent for different groups, so
contracting them recovers the original permanent. The intermediate
order is $ad$. Apply Theorem~\ref{th:main} with $\tau\le ad$.
\end{proof}

\subsection{Prescribing the output}
The singleton obstruction disappears when the target value is a count.
Here we prescribe $1/k$ in the output. In particular we must now handle
$k=4$ without ever writing $1/2$ in the answer.

\begin{theorem}\label{th:powers}
There is one deterministic algorithm that, given a Boolean formula
with its variable list and a power of two $k\ge2$ in binary, constructs
a matrix over $\{-1,1/k,1\}$ whose permanent is the number of satisfying
assignments. Its running time is polynomial in the total input length.
\end{theorem}

The four-column blocks carry the entries of the input matrix.
We can lengthen the cycle without adding any input columns.
Between two ordinary blocks insert a block with only two columns.
The two incident links will use both columns, leaving no room for a
source or filler row. This gives a factor $4/k^2$ at each insertion.
When $k=4$, for example, every insertion divides the permanent by four.

\begin{lemma}\label{lem:short}
Let $S$ have order $n-1$ over $\{0,\pm1\}$ and $D$ order $n$ over
$\{\pm1\}$, with $n\ge3$. For any integers $k\ge2$ and $t\ge0$ one
can explicitly construct a matrix $Z$ of order $4n+2t$ over
$\{-1,1/k,1\}$ satisfying
\[
 \per Z=2^{4n}(4/k^2)^t\per S\,\per D.
\]
\end{lemma}
\begin{proof}
Use the $n$ ordinary blocks of Section~\ref{sec:cycle}, followed by
$t$ two-column blocks, all in one cycle. On each ordinary block the
two incident links use the sign patterns $u$ and $v$ respectively.
On a new block the columns have labels $w=\pm1$ and \emph{both}
incident links use $w/k$.

More precisely, keep the source and filler rows on ordinary blocks
with filler $D$, and extend them by ones. Use a guard equal to $uv$
on block zero, $u$ on other ordinary blocks and $w$ on new blocks.
For every block $i$ introduce two rows indexed by $\eta=\pm1$.
On block $i$ put $\eta u$ if ordinary and $\eta w/k$ if new.
On its cyclic predecessor put $\eta v$ if ordinary and $\eta w/k$
if new. Put ones elsewhere. We correct signs at the end.

On a new block write $X=x_+-x_-$ and $T=x_++x_-$ for its two
column variables. Each pair of link rows has product $B^2-(P+Q)^2$,
where $B$ sums the $T$'s outside its endpoints and $P,Q$ are the
endpoint forms ($U,V$ as appropriate, or $X/k$).
Call the pair active when it supplies $-2PQ$. Otherwise it supplies
an even number of endpoint factors at each end.

Simultaneously reverse both signs in every ordinary block and swap the
columns of every new block. This preserves the desired coefficient,
fixes every link product, source and filler, and negates every guard
term except $E_0$. Thus only $E_0$ survives. The separate flips of
$u$ and $v$ on block zero now force both incident pairs to be active,
since the guard supplies its only $E_0$.

On any ordinary block the simultaneous flip of its two signs forces
the total number of incident endpoint factors to be even. Swapping
the two columns of a new block gives the same condition there.
Consequently the two incident pairs at every block have equal activity,
so the entire cycle is active. The ordinary blocks therefore have
exactly one $U$ and one $V$ each. As before, each must receive an odd
number of $E$'s, hence exactly one, and one filler contribution.
On a new block the two incident factors already exhaust its degree,
and $[x_+x_-]X^2=-2$.

The resulting multiplier before sign corrections is
\[
 (-2)^{n+t}8^n(-2/k^2)^t=(-1)^n2^{4n}(4/k^2)^t.
\]
Multiply each new column by its label $w$. Negate the $\eta=-1$
row of each link pair meeting at least one new block, once even if
both ends are new. Every fractional entry is now positive. If $b$
pairs meet a new block, these column and row changes contribute
$(-1)^{t+b}$. Multiply the guard by $(-1)^{n+t+b}$ to finish.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:powers}]
The case $k=2$ follows from Section~2. Write $k=2^a$ with $a\ge2$
and put $q=2a-2$, so each insertion gives $2^{-q}$.

For powers of four $n\ge4$ take a signed filler $D_n$ with
$\per D_n=2^{b_n}$, where $b_n=(4n-7)/3$. Start with the four-by-four
sign matrix of permanent eight in Section~\ref{sec:cycle}.
Lemma~\ref{lem:short} with $S=I_{n-1}$, $D=D_n$ and $t=0$ gives
$D_{4n}$ since $b_{4n}=4n+b_n$.

Let $A$ be the signed matrix of order $h$ with factor $(-2)^r$
from Section~2. Choose the least power of four $n\ge h+2q+2$.
Set
\[
 e=4n+b_n+r,\qquad t=\lceil e/q\rceil,\qquad s=qt-e.
\]
Adjoin to $A$ the scalar $[(-1)^r]$ and $s$ all-ones matrices of order
two by direct sum. The permanent becomes $2^{r+s}\#\mathrm{SAT}(\varphi)$.
Since $0\le s<q$, the order $h+1+2s$ fits in $n-1$. Pad with an
identity to obtain $S$. Lemma~\ref{lem:short} gives the count exactly,
since $4n+b_n+r+s-qt=0$. The recursive filler orders decrease
geometrically and $4n+2t=O(h+r+a)$, so writing the dense matrix
takes polynomial bit time.
\end{proof}

\subsection{Every fixed multiple of four}\label{sec:radix}
Write $k=2^a m$ with $a\ge2$ and $m$ odd. Each insertion now gives
$2^{-(2a-2)}m^{-2}$. To use $t$ insertions we must supply the factor
$m^{2t}$ inside the source. Since $t$ grows with the order of the source,
a construction using one vertex per binary digit can run out of space.
We use a larger radix.

\begin{lemma}\label{lem:integer}
Given a positive integer $N$ of binary length $L$, one can construct in
polynomial time a matrix over $\{0,\pm1\}$ of permanent $N$ and order
$O(L/\log(2+L))$.
\end{lemma}
\begin{proof}
Choose an even integer $b\ge2$ and take the base $B=2^b b!$.
First we describe how to make a path segment contribute $1$ when
traversed and $B$ when bypassed. Interpret the permanent of an adjacency matrix as
a sum over cycle covers, with row vertices sending an edge and column
vertices receiving one.

Use a directed segment of $b$ successive edges and a separate group
of $b$ vertices with every directed edge, including loops. Pair each
segment edge $x\to y$ with a distinct group vertex $z$. We use the
equality gadget of Dell et al.\ \cite[Fig.~2]{dell} with both nonzero
weights negated, as follows. Remove the segment edge, retain the ordinary loop at
$z$, and add three fresh vertices with internal adjacency matrix
\[
 H=\begin{pmatrix}-1&-1&1\\-1&-1&1\\1&1&1\end{pmatrix}.
\]
Add unit edges $x\to1$, $1\to y$, $z\to2$, $2\to z$.
A completion inside $H$ requires equal numbers of occupied port
rows and columns. Deleting any one of the first two rows and any one
of the first two columns leaves permanent zero. Using both ports
leaves the entry $1$, and using neither gives $\per H=-2$.
Thus after summation the segment edge and the extra loop through the
gadget at $z$ occur together or neither occurs.

Give each interior segment vertex a loop. A traversed segment uses
all the extra loops, leaving weight one. An unused segment leaves
its group free to permute and contributes $(-2)^b b!=B$.
All unmentioned edges are absent.

Write $N$ with $d$ digits in base $B$, most significant first, as
$e_0,\ldots,e_{d-1}$. Place $d-1$ such segments consecutively
between vertices $v_0,\ldots,v_{d-1}$, giving each $v_i$ except
$v_0$ a loop. From $v_i$ provide $e_i$ paths to a common end vertex.
These exits share one graph. Take $\ell=\lceil\log_2 B\rceil$
vertices numbered $0,\ldots,\ell-1$, with edges to all smaller
indices and to the end. Vertex $j$ has $2^j$ paths to the end.
Connect $v_i$ to the set bits of $e_i$ and put loops on all numbered
vertices. Add just one edge out of the end, back to $v_0$.
After summing the gadgets, every cover uses this return edge and
one path exiting at some $v_i$. All unused path vertices loop.
The $d-1-i$ unused segments give exactly the required contribution
$e_iB^{d-1-i}$, summed over the exits at $v_i$.

The order is $O(db+\log B)$, since the exit graph occurs only once.
Take $b=2\lceil\sqrt L\rceil$. Then $\log B=\Theta(b\log b)$
and $d\le 1+L/\log_2 B$, proving the order bound. All radix
conversions and the explicit dense output take polynomial bit time.
\end{proof}

\begin{theorem}\label{th:four}
For every fixed multiple $k$ of four there is a deterministic
polynomial-time exact reduction from $\#\mathrm{SAT}$ to the
permanent over $\{-1,1/k,1\}$. Writing $k=2^a m$ with $m$ odd,
one algorithm runs in time polynomial in the input length and
$k^{1/a}$.
\end{theorem}
\begin{proof}
We prove a slightly more flexible statement. Given a matrix $A$ of
order $h\ge1$ over $\{0,\pm1\}$ and nonnegative integers $r,p$,
we construct a representative of
\[
                  \frac{\per A}{2^r k^p}.
\]
We count $r,p$ in unary. For the stated application, take the
signed matrix of Section~2, append the scalar $[(-1)^r]$ to
correct its sign, and set $p=0$.

Put $q=2a-2$. Starting with the least power of four
$n\ge 4(h+r+ap+2q+2)$, take the signed filler $D_n$ of
Theorem~\ref{th:powers} and put
\[
 e=4n+b_n+r+ap,\qquad t=\lceil e/q\rceil,\qquad s=qt-e.
\]
Append to $A$ a matrix of permanent $m^{2t-p}$ from
Lemma~\ref{lem:integer} and $s$ all-ones blocks of order two.
Here $2t\ge p$ because $qt\ge ap$ and $q<2a$.
If the blocks do not fit in order $n-1$, multiply $n$ by four
and recompute. Once they fit, pad by identity to obtain $S$.
Lemma~\ref{lem:short} now gives
\[
 \per Z=2^{4n+b_n+s-qt}m^{-2t}m^{2t-p}\per A
        =2^{-r-ap}m^{-p}\per A.
\]

To bound the search, observe that $t=O(n/a)$ since $q\ge a$,
so the binary length $L$ of $m^{2t-p}$ is $O(1+n(\log k)/a)$.
Since $x/\log(2+x)$ is increasing for positive $x$ and
$(\log_2 k)/a\ge1$, the integer matrix has order
$O(1+n(\log k)/(a\log n))$ with an absolute constant.
The other blocks occupy $h+2s<n/4$ rows. Thus the blocks fit
once $\log n\ge C(1+(\log k)/a)$ for a sufficiently large
absolute $C$. The geometric search gives output order
\[
 O\big(h+r+ap+a+k^{O(1/a)}\big).
\]
Each step takes time polynomial in $n$ and the binary length of $k$.
\end{proof}

In particular the algorithm runs in polynomial time in the binary input length
whenever $a\ge (\log_2 k)/\log_2\log_2 k$ and $a\ge2$.
For fixed $k$ the order is linear in $h+r+p+1$, though the
constant implicit in the search can be large.

\section{A uniform construction for all even denominators}\label{sec:even}

For $k=6$ every two-column insertion supplies $4/6^2=1/9$.
Multiplication by integers and powers of $1/9$ cannot cancel a positive
power of two. We need a different way to divide, and we want its cost
to depend on the number of bits in $k$.

\begin{theorem}\label{th:even}
One deterministic algorithm takes an even $k\ge2$ in binary, a matrix
$A$ of order $h\ge1$ over $\{0,\pm1\}$, and nonnegative integers
$r,p$ in unary. In polynomial bit time it produces a matrix over
$\{-1,1/k,1\}$ with permanent $\per A/(2^r k^p)$.
For an absolute constant $C$ the output order is
$O(h+r+p\log k+(\log(2k))^C)$.
\end{theorem}

Write $k=2m$. We construct a small matrix that would divide by
$2^g m$ if we could use zeros between copies, where $g$ is of
order $\log k$. To cancel matchings between copies we use a single
row of integer coefficients. Computing those coefficients directly
might itself require counting. Instead, we encode the coefficients
as permanents and let the same cycle evaluate them.

\subsection{A path with two kinds of columns}
Take $g$ to be the least even integer with $2^{g-1}\ge 2k$, and
set $a=2g$, $b=a+g$. We first construct a sparse block $D$ of order
$b$ with
\[
 \per D=2^g m^{a-1},\qquad k^{-a}\per D=\frac{1}{2^g m}.
\]
Its first $a$ columns use $0,u,v$ where $u=k-1$ and $v=-k-1$.
The other $g$ columns use $0,-2$. Thus adding one to every entry
and dividing just the first $a$ columns by $k$ gives legal entries.

We need digits $0\le c_j<2k$ such that
\[
 m^{a-1}=\sum_{j=0}^a c_j u^{a-j}v^j.
\]
Set $N_0=m^{a-1}$. At step $j<a$ let $x_j=N_j/u^{a-j}$ and
choose $c_j$ in $[x_j,x_j+k+1)$ so that $N_j-c_j u^{a-j}$ is
divisible by $k+1$. This is possible since $k$ is even and hence
$\gcd(k-1,k+1)=1$. Put $N_{j+1}=(N_j-c_j u^{a-j})/v$.
We have $0\le x_0\le1$ and
$x_{j+1}=u(c_j-x_j)/(k+1)\in[0,u)$. Thus $c_0<k+2\le2k$ and $c_j<u+k+1=2k$ for $1\le j<a$,
and $c_a=N_a$ finishes the expansion. These rational comparisons
and modular computations use $O(a\log k)$-bit integers.

For instance, at $k=6$ we get $g=6$, $a=12$ and
\[
 (c_0,\ldots,c_{12})=(5,8,7,3,2,4,8,5,5,9,10,7,2).
\]
The digits encode $3^{11}$ using powers of $5$ and $-7$.
Use a start vertex $s$ followed by a path of $a$ vertices. Give
each path vertex a loop of weight $u$ and the edge into it from
its predecessor weight $v$. The remaining $g-1$ vertices are
numbered $0,\ldots,g-2$. From each numbered vertex include a loop,
edges to every smaller number and an edge to $s$. From the path
vertex at distance $j$ from $s$ (including $s$ itself for $j=0$)
include edges to the set bits of $c_j$. All edges entering $s$ or
a numbered vertex have weight $-2$. No other edges occur.

A cycle cover must follow an initial part of the path, exit at some
distance $j$, then return to $s$ along decreasing numbers. Unused
vertices loop. There are $2^i$ returns starting at number $i$, so
the exit contributes $c_j$ choices. Each cover uses all $g$ columns
of weight $-2$ once and has path weight $u^{a-j}v^j$.
This proves the claimed permanent of the adjacency matrix $D$.

\subsection{Cancelling matchings between blocks}
For a square matrix $B$ of order $d$ define $P_B(x)$ by summing over
all partial matchings of its rows to its columns. A matching of size $s$
contributes the product of its entries times $x^{d-s}$. Thus
$P_B(0)=\per B$ and direct sums multiply these polynomials.
Write $J$ for the all-ones matrix. Expanding by the edges taken from
$B$ gives
\[
 \per(J+B)=\mathcal L(P_B),\qquad \mathcal L(x^j)=j!.
\]
Here $\mathcal L$ is extended linearly. Each unmatched set of $j$
rows and $j$ columns can be filled from $J$ in $j!$ ways.
In particular $\mathcal L(Q-Q')=Q(0)$, as one sees on monomials.
For $P=P_D$ and $T\ge1$ we therefore want to realize
\[
 \mathcal L\big(P^{T-1}(P-TP')\big)=P(0)^T .
\]
The factor $P-TP'$ has degree at most $b$, independent of $T$.

We need a small device to specify the last factor in a product of
such polynomials. Take $b$ rows and $b+1$ columns numbered $0,\ldots,b$.
In row $i=1,\ldots,b$ put $k$ for columns $j<i$ and $-k$ elsewhere.
Subtract one from every entry and let $K_j$ denote the square matrix
after deleting column $j$. The integer span of the $P_{K_j}$ contains
$(2k)^b\mathbb Z[x]_{\le b}$.
Indeed before the subtraction the two levels differ by $2k$.
Let $L_j$ be the zero-one matrix of the first level after deletion.
Then $K_j=2k L_j+vJ$. We use the factorial rook polynomial factorization of Goldman, Joichi and White \cite{gjw}. For a zero-one Ferrers board with nested rows of weakly increasing
lengths $\lambda_i$, replacing $x^l$ by the falling factorial
$(x)_l$ in its matching polynomial gives
$\prod_{i=1}^b(x+\lambda_i-i+1)$. For integer $x\ge b$ both sides count
matchings covering all rows after adding $x$ universal columns, by
first choosing the original edges or by taking the rows in order.
For $L_j$ the first $j$ row lengths are $i$ and the others are
$i-1$. Hence the products are $(x+1)^j x^{b-j}$, an integral basis by
triangularity. For example, at $b=2$ these are $x^2,x^2+x,x^2+2x+1$.
Their successive differences recover $x$ and then $1$.
The falling-factorial substitution is itself integral
unitriangular. Finally the operation $F\mapsto 2k F+vJ$ sends each
basis monomial $x^l$ of the matching polynomial to
\[
 (2k)^{b-l}\sum_{i=0}^l\binom li^2 i!\,v^i x^{l-i}.
\]
This follows by matching another $i$ of the $l$ unused rows and
columns. The sum defines an integral unitriangular operation after
the diagonal scaling, proving the span assertion.

Use $T-1$ copies of $D$ in direct sum with the rectangular staircase
after subtracting one, with zeros between blocks. Add one everywhere.
Divide the $b+1$ staircase columns and the first $a$ columns of each
copy by $k$, leaving the other columns unchanged. The resulting
$bT$ by $bT+1$ array $F$ uses only the required alphabet.
Choose integers $w_j$ with
\[
 \sum_{j=0}^b w_j P_{K_j}=(2k)^b(P-TP').
\]
Let $w$ be the row with these entries on the staircase and zeros
elsewhere. Expanding along this last row omits one scaled staircase
column each time. Hence
\begin{align*}
 \per\begin{pmatrix}F\\w\end{pmatrix}
 &= k^{-b-a(T-1)}(2k)^b\mathcal L\big(P^{T-1}(P-TP')\big)\\
 &=2^b k^{-a(T-1)}(2^g m^{a-1})^T
 =2^{b+a-gT}m^{a-T}.
\end{align*}
The row $w$ is only an intermediate description. Its entries need
not be legal, and we will never have to compute them.

\subsection{How to use the integer row without computing it}
We will use one more source row than there are source columns.
The coefficient of each possible free row is the permanent left
after deleting it. We first construct a matrix with the required
deletion permanents.

\paragraph{Expressing each weight as a difference of counts.}
Write $P=\sum_l p_l x^l$. Apply the staircase basis calculation to
each polynomial $(2k)^b(x^l-Tl x^{l-1})$, omitting the second term
for $l=0$. It gives integers $d_{jl}$ such that
$w_j=\sum_l d_{jl}p_l$. These $d_{jl}$ are computable in polynomial
time in $\log k+\log(2+T)$. Indeed the matrices in the basis change
have order $b+1$ and polynomial bit lengths by the displayed formulas.
Exact linear solving has polynomial bit complexity, for example by
determinant bounds on all minors and fraction-free elimination.
The integral span calculation ensures integer answers.

For each $j$ write $w_j=W_{j,+}-W_{j,-}$ as follows.
A witness is a partial matching of $D$ with $l$ unused rows and
an integer from zero up to, but excluding,
\[
           \left|d_{jl}\prod_{(i,c)\text{ matched}}D_{ic}\right|.
\]
Count it in $W_{j,+}$ or $W_{j,-}$ according to the sign inside
the absolute value. A zero product has no witness. Use a bit matrix
and a fixed-width binary integer with leading zeros, so each witness
has a unique encoding. A polynomial number of bits suffices since
there are at most $b$ factors. The tests are polynomial time, and
the circuit and unique gate extensions of Section~2 therefore give
formulas with exactly these counts. This use of Section~2 requires
only the signed matrix construction with zeros. It does not invoke
the theorem we are proving.

\paragraph{Selecting a count by deleting a row.}
Index the counts by $i=(j,\pm)$. By the signed construction of
Section~2, produce matrices of permanents $(-2)^{r_i}W_i$.
Set $f=\max_i r_i$. Append to matrix $i$ a scalar $[(-1)^{r_i}]$ and $f-r_i$
all-ones blocks of order two.
Pad by identities to one common order $d$. Call these matrices
$M_i$, so $\per M_i=2^f W_i$.

Create one start vertex with no loop and one branch per $i$.
A branch is a directed path from the start through $d$ private
vertices to a distinct sink with a loop. Include the graph of $M_i$
beside the path. Couple a loop at the $j$th private vertex to an
extra loop at the $j$th vertex of $M_i$ by the equality gadget of
Section~\ref{sec:radix}. Neither of these two coupled loops is a
direct edge. Retain any original loop in $M_i$. Use unit path and
sink edges. Delete the start column from the adjacency matrix to
obtain a matrix $C$ of size $R$ by $R-1$.

Deleting sink row $i$ forces the path to that sink after the gadget
sums. On every other branch the private vertices must loop, so the
coupled loops cover the entire associated matrix with factor one.
On branch $i$ the path forbids all coupled loops, supplying $(-2)^d$
and leaving $M_i$ free. Consequently
\[
 \per(C\text{ with sink row }i\text{ deleted})
 =(-1)^d2^{d+f} W_i.
\]
Both $R$ and $d+f$ are polynomial in $\log k+\log(2+T)$.

Expand each row into four rows. Its first row carries the original
entries and the other three have zeros on the old columns. Give the
group three private columns
\[
 \begin{pmatrix}1&1&0\\1&1&1\\1&1&1\\1&1&0\end{pmatrix}.
\]
Deleting one of these four rows leaves respective private permanents
$c=(4,2,2,4)$. In a full group the first row must serve the old
columns and the other three fill the private columns. Thus deleting
row $i$ in a group gives $4^{R-1}c_i$ times the original deletion
permanent. The enlarged rectangular matrix has $4R$ rows.

\subsection{Putting the parts together}
\begin{proof}[Proof of Theorem~\ref{th:even}]

Choose $n=1+b+bu_0$ ordinary blocks, where $u_0$ is a nonnegative
integer. Call a filler column a slot. Assign the staircase and $u_0$ whole copies of $D$ to the
ordinary blocks, one column of $F$ per block. The staircase
occupies blocks $0,\ldots,b$. Assign the other
$T-1-u_0$ copies to extra single columns, paired in identical copies,
so this number must be even and nonnegative.

Use the signed links of Lemma~\ref{lem:short} with no insertions,
extended by ones on extra columns. Use its guard with sign correction
$(-1)^n$, extended on the extra columns by opposite signs on paired
copies. The $bT$ filler rows are $F$, constant on each ordinary
four-column block. For the $n$ source rows use the expanded rectangular
matrix in direct sum with a square signed matrix $B$, padded with
identity to give $n$ rows and $n-1$ columns in total. A nonzero
source entry $s$ on ordinary block $j\ne0$ is encoded as $suv$ as
before. For any zero, block zero, or extra column use a constant sign.

The guard terms on extra columns cancel by exchanging the paired copies
and the corresponding filler rows simultaneously. We take the constant
source signs equal on paired copies. The remaining guard choices are as in Section~\ref{sec:cycle}.
The flips again force the guard on block zero and an odd number
of $E$'s per ordinary block. There are at most $n+1$ such factors
from the guard and the $n$ source rows. Any excess above $n$ would
be at least two. Thus each block receives exactly one $E$, the
links must all be mixed, and one constant slot remains per block. The $n-1$ source
$E$ choices leave exactly one source row to contribute a constant,
either on an ordinary block or an extra column. Its coefficient is
the permanent after deleting that row from the source. A deletion
in the square part gives zero by imbalance. More precisely, if
$S$ is the full $n$ by $n-1$ source and $a_{ij}$ the constant coefficient
of row $i$ at slot $j$ (zero for a nonconstant entry), the effective
last filler row has entry
\[
                 \sum_i a_{ij}\per(S\text{ with row }i\text{ deleted}).
\]

Choose the source signs in each four-row group separately at every
slot. Except at the designated sink slots below, when all four are constant use signs $(+,+,-,-)$,
whose dot product with $c$ is zero. If only the first is nonconstant,
the other three can use $(+,+,-)$. On the first two private columns
all four are nonconstant, and on the third the two available weights
are both four, so use signs $+$ and $-$ in rows one and four.
For the group of designated sink $(j,\pm)$
at staircase slot $j$ use $(+,+,+,-)$, whose dot product is four,
multiplied by $(-1)^d$ and by the indicated sign. Reserve $b$ identity
columns at slots $1,\ldots,b$ so the rectangular groups are constant
on every staircase slot. Take all remaining unspecified signs positive.
The effective last row is exactly $4^R 2^{d+f}(\per B)w$.
The ordinary block calculation contributes $2^{4n}$, so the final
matrix has permanent
\[
       2^{4n+2R+d+f+b+a-gT}m^{a-T}\per B .
\]

\paragraph{Choosing the sizes.}
The matrix is square since both counts equal $4n+(bT+1-n)$.
Start with the least positive $u_0$ giving
$n=1+b+bu_0\ge4(h+r+g(p+a)+b+1)$.
Choose $T$ to be $\lceil6n/g\rceil$ or one larger, making
$T-1-u_0$ even and nonnegative. Compute the sizes of the preceding
constructions and put
\[
 s=gT-4n-2R-d-f-b-a-r-p,\qquad z=T-a-p.
\]
When both are nonnegative, form $B$ by appending to $A$ a matrix
of permanent $2^s m^z$ by Lemma~\ref{lem:integer}. The displayed
permanent then equals $\per A/(2^r k^p)$. If an exponent is negative
or the source does not fit with the reserved identity columns,
double $u_0$ and repeat.

Indeed $z\ge0$ by the initial bound, and $gT=6n+O(g)$.
Here $2R+d+f$ is bounded by a fixed polynomial in
$\log k+\log(2+n)$. Once $n$ exceeds a sufficiently large fixed
polynomial in $\log(2k)$, this cost is at most $n/2$, since any
fixed power of $\log(2+n)$ is $o(n)$. Thus $s\ge0$ for all
sufficiently large trials. Also
$s+z\log_2 m=O(n)$ since $T=O(n/g)$ and $\log_2 m\le g$.
The appended block therefore needs only $O(n/\log(2+n))$ rows.
The remaining source costs $h+4R+b$ rows including the reserved
identities, so the source fits for sufficiently large trials.
The initial $n$ is $O(h+r+gp+g^2)$ and each step increases
it by a factor of at most two. Thus it suffices to add a fixed
polynomial in $\log(2k)$ to the initial order bound.
Since $b=3g$ and $T=O(n/g)$, the final order is $O(n)$.
All trials, including the dense output, take polynomial bit time.
\end{proof}

\section{Which rational weights can the matrix represent?}
Write $\mathbb Z[1/k]=\{z/k^p:z\in\mathbb Z,\ p\in\mathbb Z_{\ge0}\}$.
The input-denominator test in Section~6.1 extends to arbitrary
rational entries for every output alphabet covered by our construction.

\begin{theorem}\label{th:range}
Fix any even $k\ge2$. The set of permanent values
of positive-order matrices over $\{-1,1/k,1\}$ is exactly
$\mathbb Z[1/k]$. Given any explicit positive-order matrix over this
ring with binary numerators and positive binary denominators, we can construct
in deterministic polynomial time a matrix over the three output
weights with the same permanent, uniformly in the binary encoding
of even $k$. For fixed $k$ and any fixed finite input alphabet
in the ring, the output order is linear in the input order.
\end{theorem}
\begin{proof}
The permanent is a sum of products, so every value belongs to the
ring. To prove the converse it suffices to give the transformation
and apply it to singletons.

Let $M$ have order $d$. Choose $c\ge0$ such that $B=k^c M$ is
integral. The maximum bit length of the reduced denominators suffices,
since all their prime factors divide $k$. This choice requires no factorization of $k$. We first represent $\per B$
as a signed permanent. Let $\ell$ be the maximum bit length of the
absolute entries, counting zero as one bit.

For each row $i$ add $\ell$ private vertices $0,\ldots,\ell-1$.
Include all forward edges among them, their loops, and an edge
from $i$ to each of them, all of weight one. From private vertex
$j$ include an edge to old column $u$ of weight
$\operatorname{sgn}(B_{iu})$ if bit $j$ of $|B_{iu}|$ is set.
There are no other edges. In a cycle cover every old row must follow
one increasing path to an old column. Unused private vertices loop,
since there is no other cycle internal to the private vertices.
There are $2^j$ paths from $i$ to private vertex $j$, one for each
subset of earlier vertices. Thus the signed sum for a fixed exit
column $u$ is $B_{iu}$. Different rows have disjoint private vertices,
so the expanded signed adjacency matrix $A$ has order $d(1+\ell)$.
Contracting the paths and summing their weights gives $\per A=\per B=k^{cd}\per M$.

Use Theorem~\ref{th:even} with $r=0$ and $p=cd$. Both $c$ and
$\ell$ are polynomially bounded in the input length, and constant
when both $k$ and the finite alphabet are fixed.
\end{proof}

The linear order cannot in general be improved. For example, representing
$\per(k^{-1}I_d)=k^{-d}$ requires at least $d$ rows. For integers
given directly in binary, Lemma~\ref{lem:integer} followed by
Theorem~\ref{th:even} gives
order $O_k(L/\log(2+L))$ for any positive $L$-bit integer.
This order is optimal up to constants since an order-$D$ output
has absolute permanent at most $D!\le D^D$.

\paragraph{Why the order must depend on $k$.}
Suppose an order-$D$ output $Z$ represents the singleton input
$[3]$. Replace every $1/k$ entry by the same indeterminate $x$
and write $f(x)$ for the resulting permanent. Since $D\ge2$,
$f(1)$ is even, whereas $f(1/k)=3$. Hence $f(x)-3$ is a
nonconstant integer polynomial with root $1/k$. By the rational
root theorem, $k$ divides its leading coefficient. This coefficient
is a sum of at most $D!$ signs, so $D!\ge k$.
Thus the order must grow at least as
$\Omega(\log k/\log\log k)$ as $k$ increases, even for a fixed
input of order one.

\appendix
\section{Unit fillers}\label{sec:units}
The following strings give $2F_b$ in row order, using \texttt{m,h,p} for $-2,1,2$. Every order-$b$ string has $b$ rows of length $b$. Their exact integer permanents are $2^b$. One can verify each certificate in integer arithmetic by setting $D(\varnothing)=1$ and $D(T)=\sum_{j\in T}D(T\setminus\{j\})(2F_b)_{|T|,j}$ for nonempty $T\subseteq\{1,\dots,b\}$, then checking that $D(\{1,\dots,b\})=2^b$. These are fixed finite certificates. The unbounded argument uses \eqref{eq:cycle}.
\small
\begin{verbatim}
3: hhm mpm mmm
4: mhmm hhhp mmmh ppmm
5: pppmp pphhh pmmmh phpmp
   phmpm
6: pphhhm pppphm mpmppm hhhphm
   phpmmp mppmpp
7: mpphmmh mmpmphm mhphhpm mppphmh
   pmppphp hhmhmmh hhhhmhm
8: mppmhhph hhmmhmhh mmphhhph hhphmpmp
   hphmmmph hpppmhhp pphmhppm hhhpmmhh
9: phmhphpmp hmmpmhmhh mmmhmmphh pmphhpppp
   hmhpmpmpp pmmmmhpmm mpmmpmhph phmmhhmph
   mmmhmhmhm
10: ppmhmhhhmh pmhmhhmhmm mhmpmhpmmh mpmpmpphmh
    pphppmhhpm pmppppmppm pmpphphmpm hhhpmppmpm
    phpmhhpphp ppphphmhhp
11: hhphhpphhhp mhmmhhhhppm phmmhhphhmp mmhhmhmppmh
    hhhmpmppmhh pphphpmphhm mmmhmhpmhhm hhmmppmmhhh
    mhpmhmppphp mpmphhhphpm ppmpmmmmmmm
12: hphhmhmmhhpp hmhmppppmpmh hphmmpphhmmh hmhmpmhmhpph
    pmpmpmhhpphm phpphhppmhhm mhhhhmhphmmp mpmhpmpphpmh
    hmhpmhhpmpmp pphmhmphhmmp mphpphpmmhhp mhhmmpmpphhm
13: pmphphmphhphh phmphmpmpmhmh mmhpphphmphmp ppmmmphmphhpp
    mhhmpmphmhppp mhpmpppmpppph mpmhhmmphmhpp hhhphmmpppppm
    pphpphpmpppmh mhpphhmphhpmm mhhpmhmphhmhm hpppppmhhmmmp
    phpmmhmppmhmp
14: mhmmpmmpppmpmh mmpphpmpmhppmp hhpphmphpmmpmm hhmphmpphmphhm
    mhpmmpppmhpmmm mhmhppmmhhhmhh mmmhphmphpmpmh pppmmpphhhpmpm
    mmmpppphhpmpph mppmphmmpphmph pmphhhppmmpmhh pppmpmppmmpmpm
    pppmpmphppmpmm hmhhmpmpmhmmph
15: mmhhmmpphhmphpm hmmmmpphhmhpmmh hphppmpphpmhmmm pmmphpphpphhmhh
    mpmpmpppmhhmhhp mpphpmmmhmhhpmp mpphhmppmmhhphp phmmphpmmmpmhmm
    phpmhpmmmhphmpp phhhpphhmpphphp phhhhhpmphhmmmp mmmmhmmpphmphmm
    pmpmhpmmppmhhhm hhppmpmhhhhmpph mmmhmhhmmmhpmhp
\end{verbatim}
\normalsize

\par\medskip\noindent\textbf{Acknowledgment.} Mira directed the research. OpenAI assistants developed the proofs and certificates, wrote the paper and reviewed the proofs. Google's Gemini 4 Neon High reviewed the exposition.

\end{document}